\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.96in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Predicting a spin glass from noisy couplings},pdfauthor={Yan Ru Pei},pdfkeywords={spin glass, Edwards-Anderson model, relative entropy, Gibbs measure, decision tree, site overlap}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\KL}{KL}
\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\diag}{diag}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{\bfseries Predicting a spin glass from noisy couplings}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026}
\begin{document}
\maketitle
\begin{center}\small\DOI{10.5281/zenodo.25122516}\end{center}
\begin{abstract}
How well can one predict a spin configuration from noisy observations of the couplings? We compare the conditional law of a Gibbs sample with the Gibbs law that uses the observations directly. On the Gaussian Edwards--Anderson square, each coefficient in a competing model may read a bounded number of observed bonds, chosen adaptively anywhere in the square. We allow arbitrary measurable outputs and multispin interactions of bounded size and incidence. At polynomially small residual variance $u$, the best reduction in expected relative entropy has order $L^2u^2$ on a square of side $L$. Shrinking the observations to the conditional means of the couplings attains this order. We also prove a dimension-free stability estimate for the square root of predictive relative entropy. At a prescribed noise level, an expected loss of order at most $L$ along a subsequence would imply absence of site order. The low-temperature loss bound remains open.
\end{abstract}

\section{Prediction from observed bonds}

Let $J$ be the couplings of a spin glass and draw one equilibrium spin configuration $\sigma$ at $J$. An observer sees a noisy array $Y$ of the same marginal law as $J$. One prediction uses $Y$ in place of $J$ in the Hamiltonian. Another uses the conditional law of $\sigma$ given $Y$, a mixture of Gibbs measures. The second prediction is exact but may require averaging over all the hidden disorder. How much of the difference can be recovered by modifying each interaction using just a few, possibly distant, entries of $Y$ per coefficient?

Take the free square $\Lambda=\{1,\ldots,L\}^2$ with $V=L^2$ vertices and nearest-neighbor edge set $E$. Write $\sigma_A=\prod_{i\in A}\sigma_i$ for Ising spins, and $X_e=\sigma_e$ for an edge product. Fix $0<\beta<\infty$. For independent standard Gaussian arrays $Y,G$ on $E$ set
\[
 J=rY+\sqrt u\,G,\qquad r=\sqrt{1-u},\qquad 0\le u\le1 .
\]
At fixed couplings $y$ write $\mu_y(\sigma)\propto\exp(\beta\sum_e y_e X_e)$. Given $J$, the sample has law $\mu_J$ independently of $Y$. Define
\begin{equation}\label{eq:loss}
 \nu_Y=\E[\mu_J\mid Y],\qquad
 K_L(u)=\E\KL(\nu_Y\Vert\mu_Y),\qquad
 \mathcal L(\pi)=\E\KL(\nu_Y\Vert\pi_Y).
\end{equation}
Logs are natural. Losses refer to the full configuration, with no volume normalization.

\paragraph{Competing predictions.}
Fix $d\ge4$. Choose a deterministic collection $\mathcal H$ of distinct nonempty subsets of $\Lambda$, containing every edge. Each set has at most $d$ vertices, and each vertex occurs in at most $d$ sets. The prediction is
\[
 \pi_y(\sigma)\propto\exp\Big(\sum_{A\in\mathcal H}\theta_A(y)\sigma_A\Big).
\]
Each coefficient has its own budget of $k$ coordinate queries to $y$. Each query, the stopping decision and the finite real output are measurable functions of the preceding queries and answers for that coefficient. Shared randomness independent of $(J,Y)$ is allowed, with loss averaged over the seed after taking relative entropy. There is no distance bound on the queries, nor any regularity or moment condition on the coefficients. Write $\mathcal P_{d,k}$ for this class, allowing all such collections. For instance, a coefficient may first read its own bond and use its sign to choose between two distant bonds for its next query.

\begin{theorem}\label{th:fit}
Fix $a>0$ and $0<\eta<1$. For all sufficiently large $L$, $0<u\le L^{-a}$ and integers $1\le k\le u^{-\eta}$,
\begin{equation}\label{eq:gain}
 c_\beta V u^2
 \le K_L(u)-\mathcal L(\mu_{rY})
 \le K_L(u)-\inf_{\pi\in\mathcal P_{d,k}}\mathcal L(\pi)
 \le C_{\beta,d} V u^2 k^2 .
\end{equation}
Here $\mathcal L(\mu_{rY})$ denotes the loss of the rule $y\mapsto\mu_{ry}$.
\end{theorem}

Thus a single read per bond achieves the order of the best gain for every fixed budget. This does not identify the best dependence on growing $k$.

\begin{theorem}\label{th:absence}
Let $u_L=L^{-1/2}(\log L)^{-3/2}$ for $L\ge3$. Suppose there are predictions $\pi^{(L)}\in\mathcal P_{d,k_L}$ at these noise levels with $d$ fixed and $k_L=O((\log L)^{3/2})$ such that
\begin{equation}\label{eq:criterion}
 \liminf_{L\to\infty} \frac{\mathcal L(\pi^{(L)})}{L}<\infty .
\end{equation}
Then for independent Gibbs samples $\sigma,\tau$ at the same $J$,
\[
 \lim_{L\to\infty}\E\left\langle
 \left(\frac1V\sum_i \sigma_i\tau_i\right)^2\right\rangle_J=0 .
\]
\end{theorem}

In particular, if the zero-field second moment has positive limit superior, the loss divided by $L$ must tend to infinity even on sizes different from those witnessing order. We do not know if \eqref{eq:criterion} holds at low temperature.

\paragraph{Two steps of the argument.}
For Theorem~\ref{th:fit}, the gain is linear in the changes to the interactions, less a relative entropy cost. We bound the cost by conditioning on a color class of spins. In the linear term the crucial object is the change in a spin moment \emph{averaged over all unread bonds}. Gaussian stationarity leaves only the queried coordinates to perturb. This works even if different coefficients read different entries of the array.

For Theorem~\ref{th:absence}, $V u_L^2 k_L^2=O(L)$, so \eqref{eq:gain} lets us use $K_L$ in \eqref{eq:criterion}. To pass from selected sizes to all sizes we prove a stability estimate for $\sqrt{K_L}$ under changes in the interaction strengths. It allows us to remove the bonds between tiles. The remaining step uses the joint law of the disorder and one equilibrium sample to bound sums of squared bond covariances, to which the spatial criterion in \cite[Theorem 6]{site} applies.

\paragraph{Related work.}
The product structure left after adaptive queries is also basic to the revealment inequalities of O'Donnell et al.~\cite[Theorem 3.2]{osss}. Here we estimate a conditional change under Gaussian noise directly. For the local cost, compare the logistic separation estimate in Gaitonde and Mossel \cite[Fact 3.3 and \S5]{gm}, who credit Klivans and Meka for that estimate. Jayakumar et al.~\cite[Theorem 2]{jlmv} bound the possible improvement in pseudolikelihood for samples from a strongly metastable law. Our loss uses joint probabilities and our inputs are observations of disorder.

The disorder density conditioned on a spin sample has the inverse partition function familiar from Nishimori \cite[\S II A]{nish}. Boursier and Mourrat \cite[proof of Proposition 5.4]{bm} use conditional log-concavity in a mean-field setting. The Gaussian entropy and Fisher information identities below are classical. See Ledoux, Nourdin and Peccati \cite[(2.13)--(2.15)]{lnp14}, \cite[(17)--(21)]{lnp16} and Wibisono \cite[Lemma 3.1]{wib} for related dissipation formulas. Our stability estimate compares different Hamiltonian strengths by canceling a score term before applying a variance inequality.

\section{How much can fitting recover?}

\subsection{The cost of changing the interactions}

Fix the seed. Write $z_A=\theta_A(y)-\beta y_A$ on edges, with $y_A$ the corresponding coordinate, and $z_A=\theta_A(y)$ otherwise. Let $T_r f(y)=\E_G f(ry+\sqrt u\,G)$ and $m_A(y)=\mu_y(\sigma_A)$, using a measure applied to a function for its expectation. The log likelihood ratio of $\pi_y$ to $\mu_y$ is $\sum_A z_A \sigma_A$ minus a constant. Taking its mean under each of $\nu_y$ and $\mu_y$ gives
\begin{align}
 B(y)&=\KL(\nu_y\Vert\mu_y)-\KL(\nu_y\Vert\pi_y)\notag\\
 &=\sum_A z_A(T_r m_A-m_A)(y)-\KL(\mu_y\Vert\pi_y).                     \label{eq:gain2}
\end{align}

For each vertex $v$ let $N_v$ be the union of the sets in $\mathcal H$ containing $v$, and $M_v=\sum_{e:e\cap N_v\ne\varnothing}|y_e|$. Assign each $A$ to one vertex $v(A)\in A$.

\begin{lemma}\label{lem:cost}
For a constant $c_d>0$ there is a lower bound
\[
 \KL(\mu_y\Vert\pi_y)\ge\sum_A w_A\min(z_A^2,|z_A|),
 \qquad w_A=c_d\exp(-4\beta M_{v(A)}).
\]
\end{lemma}

\begin{proof}
Color the vertices with at most $d^2+1$ colors so that no two in one set of $\mathcal H$ have the same color. This is possible by greedy coloring since $|N_v|\le d^2$. Conditional on the complement of a color, both measures factor over the spins of that color. The chain rule bounds the full divergence below by the sum over that color of expected single-spin conditional divergences, with the complement sampled under $\mu_y$.

For the spin at $v$, the two fields are $h$ and $h+t$ where
\[
 |h|\le\beta M_v,\qquad t=\sum_{A\ni v}z_A\sigma_{A\setminus\{v\}} .
\]
The divergence is $\log\cosh(h+t)-\log\cosh h-t\tanh h$. In the integral Taylor remainder restrict to distances from $h$ at most $\min(1,|t|/2)$. The second derivative there is at least $e^{-2|h|-2}$, giving a lower bound $c e^{-2|h|}\min(t^2,|t|)$.

On $N_v\setminus\{v\}$ every assignment has probability at least $2^{-|N_v|}e^{-2\beta M_v}$ under $\mu_y$, by conditioning on all remaining spins. Under uniform signs the monomials in $t$ are orthogonal, so some assignment has $|t|\ge(\sum_{A\ni v} z_A^2)^{1/2}$. Use that assignment. Its cost controls each summand assigned to $v$, and there are at most $d$ of them. Summing over colors and dividing by their count proves the lemma.
\end{proof}

\subsection{Averaging over unread bonds}

\begin{proof}[Proof of the upper bound in Theorem~\ref{th:fit}]
We can assume finite expected fitted loss. Put
\[
 T=\sqrt{30\log(L/u)},\qquad \mathcal E=\{\max_e |Y_e|\le T\}.
\]
The probability of $\mathcal E^c$ is at most $4L^{-13}u^{15}$. Since
$B(y)\le V\log 2+2\beta\sum_e|y_e|$, its contribution to the expected gain is at most $C_\beta V L^{-13/2}u^{15/2}$ by Cauchy--Schwarz.

On $\mathcal E$ we may integrate each term in \eqref{eq:gain2} separately. Indeed every $\nu_y(\sigma)$ is bounded below there by a positive constant depending on $L,\beta,u$, by restricting $G$ to its unit cube. Finite expected loss thus gives integrability on this event of $-\log\pi_Y(\sigma)$ for every $\sigma$. Taking the uniform spin average of $\sigma_A\log\pi_Y(\sigma)$ recovers $\theta_A(Y)$ by orthogonality.

Under the conditional law on $\mathcal E$ the entries of $Y$ are independent truncated normals. Augment the queries for an edge coefficient by its baseline coordinate if necessary, so $z_A$ is determined by a transcript $\mathcal T_A$ reading at most $k+1$ distinct coordinates. Suppress repeated reads. Denote the random set read by $S$. Given the transcript, all unread variables still have their independent truncated laws. This follows successively because the next index is a function of the preceding answers.

Let $b_A=\E[(T_r m_A-m_A)(Y)\mid \mathcal T_A,\mathcal E]$. Replacing the unread variables in this expectation by ordinary independent standard normals costs at most $C L^{-13}u^{15}$, uniformly in the transcript, by coupling and the same Gaussian tail bound. Now the noise on unread coordinates preserves their distribution. Only the coordinates in $S$ need to be changed, one at a time. At any values of the other coordinates,
\[
 \partial_f m_A=\beta\Cov_{\mu_y}(\sigma_A,X_f),\qquad
 \partial_f^2m_A=-2\beta m_f\partial_f m_A .
\]
These derivatives have absolute values bounded by $\beta$ and $2\beta^2$. The mean and second moment of the change of a read value $y_f$ are $(r-1)y_f$ and $u+(1-r)^2y_f^2$. Taylor's formula therefore gives
\begin{equation}\label{eq:transcript}
 |b_A|\le C_\beta u\sum_{f\in S}(1+|Y_f|+uY_f^2)+C L^{-13}u^{15}.
\end{equation}
The transcript is held fixed throughout this comparison.

On $\mathcal E$ every $w_A$ is at least $c_d e^{-16\beta d^2 T}$. Since $u\le L^{-a}$ gives $T=O_a(\sqrt{\log(1/u)})$ and $k\le u^{-\eta}$ with $\eta<1$, the bound in \eqref{eq:transcript} is smaller than every $w_A$ for large $L$. Moreover
\[
 \E[w_A^{-2}\mid\mathcal E]\le C_{\beta,d},\qquad
 \E[b_A^4\mid\mathcal E]^{1/4}\le C_\beta uk .
\]
The first estimate uses Gaussian exponential moments for at most $4d^2$ variables. For the second, every fresh read has bounded eighth moment conditionally on the past, uniformly for $T\ge1$. Pad the sum with zeros after stopping and use the triangle inequality in $L^4$.

In the expectation of \eqref{eq:gain2} on $\mathcal E$, condition each linear term on its own transcript to replace the moment difference by $b_A$. Lemma~\ref{lem:cost} then allows the pointwise estimate
\[
 z_A b_A-w_A\min(z_A^2,|z_A|)\le b_A^2/(4w_A).
\]
No measurability of the weights in the transcripts is required. By Cauchy--Schwarz the expected bound per term is at most $C_{\beta,d}u^2 k^2$. There are at most $dV$ terms. Restoring the exceptional event and averaging over the seed proves the upper bound.
\end{proof}

\subsection{The gain from one query}

\begin{proof}[Proof of the lower bound in Theorem~\ref{th:fit}]
Write $p(t)=\E\log\sum_\sigma\exp(t\beta\sum_e J_e X_e)$ and
$\kappa=p'(1)=\beta^2\sum_e\E(1-m_e(J)^2)$, the latter by Gaussian integration by parts. Since $\E[Y\mid J]=rJ$, the expected log likelihood ratio of $\mu_{rY}$ to $\mu_Y$ under the sample from $J$ gives
\[
 K_L(u)-\mathcal L(\mu_{rY})=p(1)-p(r)-r(1-r)\kappa .
\]
By concavity of $s\mapsto p(\sqrt{s})$ from \cite[Theorem 1]{variance}, $p(1)-p(r)\ge(1-r^2)\kappa/2$. The gain is at least $(1-r)^2\kappa/2\ge u^2\kappa/8$. For each edge, condition on all spins except one endpoint. If the at most four couplings at that vertex have modulus at most one, the conditional variance of the edge product is at least $1/\cosh^2(4\beta)$. The event has probability bounded below uniformly, so $\kappa\ge c_\beta V$ for $L\ge2$. This prediction uses only one query per edge.
\end{proof}

\section{Stability under changes of strength}\label{sec:strength}

We now keep the observation parameter $u$ fixed and vary the Hamiltonian. Let $\mu$ be a probability measure on a compact metric space, and $X_i$ a finite list of continuous functions with values in $\R^{n_i}$. Use independent standard Gaussian blocks $J_i$, with the same observation model as before. For real strengths $b_i$, define
\[
 \frac{d\mu_{b,J}}{d\mu}(\sigma)
 =Z_b(J)^{-1}\exp\Big(\sum_i b_i J_i\cdot X_i(\sigma)\Big),
 \quad p(b)=\E\log Z_b(J),\quad
 K_b=\E\KL\big(\E[\mu_{b,J}\mid Y]\Vert\mu_{b,Y}\big).
\]
This notation for $p$ and $K$ is local to this section. Assume that any two points of the support of $\mu$ can be interchanged by a measurable $\mu$-preserving map $T$ with $X_i(T\sigma)=U_iX_i(\sigma)$ for all points of the support, using orthogonal matrices $U_i$ depending on the pair. Then $c_i=\|X_i\|^2$ is constant. On the Ising cube with uniform prior and monomial interactions one can multiply each spin by the product of the two corresponding spins in the pair.

Write $X$ for the concatenated vector, $m$ and $C$ for its thermal mean and covariance at $J$, and set
\[
 B=\bigoplus_i b_i I_{n_i},\qquad
 D=\diag(\E\tr C_{ii}),\qquad H=\nabla_b^2 p .
\]
We use $\nabla_b p=Db$ by Gaussian integration by parts and the strength bound of \cite[Theorem 2]{variance},
\begin{equation}\label{eq:matrix}
 0\preceq H\preceq D\preceq\diag(c_i).
\end{equation}

\begin{theorem}\label{th:stability}
For every direction $w$ and $0\le r\le1$,
\begin{equation}\label{eq:deriv}
 |\partial_w K_b|^2\le
 2K_b\,w^\top[D+(2r^4-2r+r^2)H]w .
\end{equation}
In particular for every pair of strength vectors,
\begin{equation}\label{eq:stability}
 |\sqrt{K_b}-\sqrt{K_{b'}}|
 \le\sqrt{\tfrac12\max\{1,(1-r)^2+2r^4\}}\,
     \Big(\sum_i c_i(b_i-b_i')^2\Big)^{1/2}.
\end{equation}
The prefactor is at most one.
\end{theorem}

\subsection{The conditional score and its prediction error}

Draw $\sigma$ at $J$ as before. Write $\gamma$ for standard Gaussian measure on the entire disorder space. At a fixed $\sigma$ put
\[
 h(J)=\frac{d\mu_{b,J}}{d\mu}(\sigma),\quad Q=h\gamma,\quad h_r=T_r h .
\]
The integral of $h$ against $\gamma$ is one at every $\sigma$ in the support. Indeed it has the same value at the two points of any pair by the orthogonal change of disorder variables and invariance of $\mu$. Its $\mu$-average is one. Thus $\sigma$ has law $\mu$, $Q$ is the conditional law of $J$ given $\sigma$, and $h_r\gamma$ that of $Y$ given $\sigma$ by Gaussian reversibility. All unsubscripted expectations below average also over $\sigma$.

Let
\[
 \xi=\nabla_J\log h=B(X(\sigma)-m),\qquad
 \zeta=\E[\xi\mid Y,\sigma],\qquad
 \kappa=\E\|\xi\|^2=b^\top Db ,
\]
and define
\[
 A(u)=\E\|\xi-\zeta\|^2,\qquad F(u)=\int_0^u A(v)\,dv .
\]
Dependence on $b$ is implicit. In finite dimension the bounded features give bounded derivatives of $\log h$ in $J$ at each positive order. The likelihood and its reciprocal are bounded by exponentials of linear growth in $\|J\|$, locally uniformly in $b$. The same bounds for $h_r$ and its reciprocal follow by averaging and Jensen. These estimates, allowing polynomial factors for strength derivatives, justify the differentiations and endpoint limits below.

\begin{lemma}\label{lem:identity}
One has
\begin{equation}\label{eq:identity}
 2K_b=(1-r)^2\kappa+F(u),\qquad
 uA(u)\le 2F(u)\le 2uA(u).
\end{equation}
\end{lemma}

\begin{proof}
Write $i(u)=I(\sigma;J\mid Y)=\E_\sigma[\Ent_\gamma h-\Ent_\gamma h_r]$, where $\Ent_\gamma f=\int f\log f\,d\gamma$ for densities. By conditioning,
\[
 K_b+i(u)=\E\KL(\mu_{b,J}\Vert\mu_{b,Y})=(1-r)\kappa .
\]
The log partition terms cancel in expectation and the exponent contributes $(1-r)b\cdot\nabla_b p$.

For $t=-\log r$, $h_r$ evolves under $\Delta-y\cdot\nabla$ and $\nabla\log h_r=r\zeta$. Gaussian integration by parts yields $d\Ent_\gamma h_r/dt=-\int\|\nabla\log h_r\|^2 h_r\,d\gamma$. Since $du/dt=2r^2$, we have $2i'(u)=\kappa-A(u)$, proving the first identity by integration.

For the inequalities it suffices to show that $A$ is increasing in the weak sense and concave, since $A(0)=0$. Define
\[
 M=\E[BCB\mid Y,\sigma]-\Cov(\xi\mid Y,\sigma).
\]
For $u>0$ the Hessian of the log of the Gaussian convolution of $h$ at center $rY$, taken in that center, is $-M$ by differentiating $h$. Differentiating the kernel instead gives $-I/u+\Cov(J\mid Y,\sigma)/u^2$. The conditional potential of $J$ has Hessian $I/u+BCB$. Thus $M\succeq0$ by the variance inequality of Brascamp and Lieb, as stated in \cite[(1.3)]{ccl}. Also $\nabla_Y\zeta=-rM$.

At fixed $\sigma$, both numerator and denominator of $\zeta=T_r(h\xi)/h_r$ evolve under the same Gaussian generator. Differentiating $\int\|\zeta\|^2 h_r\,d\gamma$ in $t$ and integrating the two generator terms against $2\zeta$ and $-\|\zeta\|^2$ gives $-2\int\|\nabla\zeta\|_F^2 h_r\,d\gamma$. Hence $A'(u)=\E\tr M^2$. For $0<u_1<u_2<1$ generate $Y_2$ by adding independent Gaussian noise to $Y_1$ with correlation $r_2/r_1$. Conditional total variance gives $M_2\preceq\E[M_1\mid Y_2,\sigma]$. Monotonicity of the trace of the square in positive semidefinite order and Jensen show that $A'$ is nonincreasing. Continuity covers the endpoints.
\end{proof}

\subsection{Cancellation before the variance estimate}

We use an elementary consequence of integration by parts. For a smooth probability density $q=e^{-W}$ on Euclidean space with $\nabla^2 W\succeq I$, put $L_q=-\Delta+\nabla W\cdot\nabla$. For smooth compactly supported $\psi$,
\begin{equation}\label{eq:bochner}
 \E_q(L_q\psi)^2=\E_q\big[\|\nabla^2\psi\|_F^2+
       \nabla\psi^\top\nabla^2 W\nabla\psi\big].
\end{equation}
Indeed integrate once, commute the gradient with $L_q$, then integrate in each coordinate. If $g$ is smooth and square integrable and
$|\E_q\nabla g\cdot\nabla\psi|\le B_0\|L_q\psi\|_2$ for all these tests, then $\Var_q(g)\le B_0^2$, with norms taken in $L^2(q)$.

For completeness, the images of the tests are dense in the centered subspace. A function $f\in L^2(q)$ orthogonal to all images has $v=f e^{-W/2}$ satisfying $\Delta v=(\|\nabla W\|^2/4-\Delta W/2)v$ in distributions, by conjugation. Both $v$ and $\Delta v$ are locally square integrable. Mollify locally and apply to the mollifications $z$ the inequality
\[
 \int\chi^2\|\nabla z\|^2
 \le 2\|\chi z\|_2\|\chi\Delta z\|_2+4\int z^2\|\nabla\chi\|^2
\]
for smooth compact cutoffs, by integration by parts with Lebesgue measure. Weak compactness gives local square-integrable first derivatives for $v$ and hence $f$. The weak equation $\operatorname{div}(q\nabla f)=0$ now admits $\chi^2 f$ as a test by approximation, giving
$\int\chi^2\|\nabla f\|^2 q\le4\int f^2\|\nabla\chi\|^2q$. Cutoffs equal to one on increasing balls with gradient tending uniformly to zero show that $f$ is constant. This proves density and the variance assertion follows by pairing $g$ with $L_q\psi$.

\begin{proof}[Proof of Theorem~\ref{th:stability}]
Take $0<r<1$. Let
\[
 \Theta=\partial_w\log h=\sum_i w_i J_i\cdot(X_i(\sigma)-m_i),
 \qquad g=r^2\log h-T_r\log h_r .
\]
We have $\E[\Theta\mid\sigma]=0$ since $\int h\,d\gamma=1$. Conditioning on $J$ gives $\E\Theta^2=w^\top H w$ and $\E[\Theta\log h]=w^\top H b$. By reversibility,
$\partial_w i=\E[\Theta(\log h-T_r\log h_r)]$.
Since $\kappa=b\cdot\nabla_b p$,
$\partial_w\kappa=w^\top(D+H)b$. Differentiating $K_b=(1-r)\kappa-i$ therefore yields
\begin{equation}\label{eq:cancel}
 \partial_w K_b=(1-r)w^\top(D-rH)b-\E[\Theta g].
\end{equation}

The factor $r^2$ in $g$ makes its gradient a prediction residual. Indeed $\nabla_J g=r^2(\xi-\E[\zeta\mid J,\sigma])$. At fixed $\sigma$, for every test as in \eqref{eq:bochner},
\[
 \E_Q \nabla g\cdot\nabla\psi
 =r^2\E\big[(\xi-\zeta)\cdot
   (\nabla\psi-\E[\nabla\psi\mid Y,\sigma])\mid\sigma\big].
\]
By the conditional Poincar\'e bound with constant $u$ in $J$ given $Y,\sigma$, the squared pairing is at most
\[
 r^4\E[\|\xi-\zeta\|^2\mid\sigma]\,u\,\E_Q\|\nabla^2\psi\|_F^2 .
\]
The potential of $Q$ has Hessian $I+BCB$. Apply \eqref{eq:bochner} and its variance consequence, then average in $\sigma$. We obtain
\[
 \E_\sigma\Var_Q(g)\le r^4 u A(u),\qquad
 |\E[\Theta g]|\le r^2\sqrt{2 F(u)\,w^\top H w}
\]
by Lemma~\ref{lem:identity} and conditional centering of $\Theta$.

On the positive diagonal support of $D$, set $P=D^{-1/2}H D^{-1/2}$. Both forms vanish on the omitted coordinates. Since $0\preceq P\preceq I$,
$(I-rP)^2\preceq I-(2r-r^2)P$. Thus
\[
 |w^\top(D-rH)b|^2\le\kappa\,w^\top[D-(2r-r^2)H]w .
\]
In \eqref{eq:cancel} apply Cauchy--Schwarz with the factors $(1-r)\sqrt\kappa$ and $\sqrt{F(u)}$. Their squared sum is $2K_b$ by \eqref{eq:identity}, giving \eqref{eq:deriv}. The endpoints follow by continuity. Use \eqref{eq:matrix} when the coefficient of $H$ is positive, and drop the $H$ term otherwise. Integrating the resulting derivative bound for $\sqrt{K_b+\epsilon}$ along a line segment and sending $\epsilon$ to zero gives \eqref{eq:stability}. The convex polynomial $(1-r)^2+2r^4$ is at most two on $[0,1]$.
\end{proof}

\section{Passing from selected sizes to all sizes}

Return to the square and write $q_L(u)=K_L(u)/L^2$. We first compare predictive losses, then relate them to bond fluctuations.

\begin{lemma}\label{lem:tiles}
There is a limit $q(u)=\lim_{L\to\infty}q_L(u)$ with
\begin{equation}\label{eq:grid}
 |\sqrt{q(u)}-\sqrt{q_R(u)}|\le\beta\sqrt{2/R}\qquad (0\le u\le1).
\end{equation}
Moreover,
\begin{equation}\label{eq:lim}
 \liminf_{u\downarrow0}\frac{q(u)}{u^2\log^3(1/u)}<\infty
 \quad\Longleftrightarrow\quad
 \liminf_{\substack{R\to\infty\\R\ {\rm dyadic}}}
 \frac{K_R(u_R)}{R}<\infty .
\end{equation}
\end{lemma}

\begin{proof}
Use $\lfloor L/R\rfloor^2$ disjoint $R$-squares placed in a grid in one corner of the $L$-square, $L\ge R$. Set all strengths outside the internal edges of those squares to zero. Their number $m$ is at most $2L^2/R+4RL$ by counting horizontal and vertical edges. The retained Gibbs and predictive laws both factor over the tiles and isolated vertices. Thus with $\alpha=R^2\lfloor L/R\rfloor^2/L^2$, \eqref{eq:stability} gives
\[
 |\sqrt{q_L(u)}-\sqrt{\alpha q_R(u)}|\le\beta\sqrt m/L .
\]
Comparison with the zero vector of strengths gives $q_L(u)\le2\beta^2$. Taking $L\to\infty$ at fixed $R$ bounds the difference of the upper and lower limits of the square roots by $2\beta\sqrt{2/R}$. This proves convergence and \eqref{eq:grid}.

By Lemma~\ref{lem:identity}, $q_L$ and hence $q$ are nondecreasing in $u$. Along the dyadic grid, $u_R^2\log^3(1/u_R)$ is comparable with $1/R$, and consecutive $u_R$ have ratio bounded away from zero. For the forward implication round each noise level down to the next grid point. The loss $q$ cannot increase, and the denominator changes by at most a fixed factor. Apply \eqref{eq:grid} to obtain the finite-size bound. Conversely, \eqref{eq:grid} along any sequence with $K_R(u_R)/R$ bounded gives $R q(u_R)$ bounded there. This direction does not require dyadic sizes.
\end{proof}

\subsection{What one equilibrium sample leaves unknown}

Write $m_e(J)=\mu_J(X_e)$ and $C_{ef}(J)=\Cov_{\mu_J}(X_e,X_f)$. Define the per-site error
\[
 A_L(u)=\frac1V\sum_e\E\Var(m_e(J)\mid Y,\sigma).
\]
In the notation of Section~\ref{sec:strength}, $A(u)=\beta^2 V A_L(u)$ since the observed $\sigma$ fixes every $X_e(\sigma)$. In particular, \eqref{eq:identity} gives
\begin{equation}\label{eq:control}
 \beta^2 u A_L(u)/4\le q_L(u)
 \le \beta^2 u^2+\beta^2 u A_L(u)/2 ,
\end{equation}
where $\kappa\le 2\beta^2 V$.

\begin{lemma}\label{lem:posterior}
For any edge $e$ and deterministic nonempty set $B$ of $n$ edges,
\begin{equation}\label{eq:local}
 \E\Var(m_e(J)\mid Y,\sigma)
 \ge \frac{\beta^2 u\,\E\sum_{f\in B}C_{ef}^2}
 {1+u((1+5\beta^2)n-1)} .
\end{equation}
\end{lemma}

\begin{proof}
Put $g=m_e(J)$ and $w=\nabla_{J_B}g$. At fixed $Y,\sigma$, the conditional density of $G$ is proportional to
\[
 \exp\big(-\|G\|^2/2+\beta J\cdot X(\sigma)-\log Z(J)\big),
\]
where $Z$ is the partition function and $J=rY+\sqrt u\,G$. Write $\delta_B$ for the adjoint of $\nabla_{G_B}$ in this density. The random variable $\delta_B w$ has conditional mean zero. Integration by parts gives
\[
 \E[(g-\E[g\mid Y,\sigma])\delta_B w]=\sqrt u\,\E\|w\|^2 .
\]
A second integration, or \eqref{eq:bochner} applied in the $G_B$ coordinates to $g/\sqrt u$ for $u>0$, gives
\[
 \E(\delta_B w)^2=\E\|w\|^2+
 u\beta^2\E[w^\top C_{BB} w]+u\E\|\nabla_{J_B}^2 g\|_F^2 .
\]
Derivatives of the spin means are bounded and the conditional density has Gaussian tails, justifying the integrations without compact support. The right side now uses just the original standard Gaussian law of $J$. We have $C_{BB}\preceq nI$ by the trace bound.

Expand $g$ in orthonormal Gaussian Hermite polynomials. At multi-index $\lambda$ let $\ell=\sum_{f\in B}\lambda_f$. The squared coefficient enters the gradient and Hessian energies with factors $\ell$ and $\ell(\ell-1)$, respectively, by the derivative recurrence and Parseval. Since $\ell^2\le n\sum_{f\in B}\lambda_f^2$,
\[
 \E\|\nabla_{J_B}^2g\|_F^2
 \le (n-1)\E\|w\|^2+n\sum_{f\in B}\E(\partial_f^2 g)^2
 \le ((1+4\beta^2)n-1)\E\|w\|^2 ,
\]
using $\partial_f^2g=-2\beta m_f\partial_f g$. Apply Cauchy--Schwarz to the first pairing and use $w_f=\beta C_{ef}$. If $u=0$ or the gradient energy vanishes, the claim is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:absence}]
At $u=u_L$ the gain bound in \eqref{eq:gain} is $O(L)$ for the allowed budgets, enlarging any zero budget to one. Thus \eqref{eq:criterion} gives a subsequence with $K_L(u_L)/L$ bounded. Lemma~\ref{lem:tiles} gives the left side of \eqref{eq:lim}.

Let $d(e,f)$ be the smallest sup-norm distance between endpoints. For $0<u<1$ take in \eqref{eq:local} all $f$ with $d(e,f)\le u^{-1/2}$. There are at most $C/u$ such edges. Summing and using \eqref{eq:control} gives
\[
 \E\Big[\frac1V\sum_{d(e,f)\le u^{-1/2}} C_{ef}^2\Big]
 \le C_\beta A_L(u)/u\le C'_\beta q_L(u)/u^2 .
\]
By Jensen, taking $L\to\infty$ first at fixed $u$ and then using \eqref{eq:lim} with $s=u^{-1/2}$ gives
\[
 \liminf_{s\to\infty}
 \frac{\limsup_{L\to\infty}\E\big[(V^{-1}\sum_{d(e,f)\le s}C_{ef}^2)^{1/2}\big]}
      {(\log s)^{3/2}}<\infty .
\]
This is the distance hypothesis of \cite[Theorem 6]{site}, with ordered edge pairs. Its conclusion is vanishing of the spatial average of $\E|\mu_J(\sigma_i\sigma_j)|$, which dominates the second moment in Theorem~\ref{th:absence}.
\end{proof}

Theorem~\ref{th:fit} compares two losses, without controlling their common size. In particular the gain guaranteed by one read at $u_L$ is of order $L/(\log L)^3$. An upper bound for the remaining prediction loss is the missing step in applying Theorem~\ref{th:absence} at low temperature.

\end{document}